\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,textwidth=166mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Lip0(X) and Lip0(Y) are isomorphic for infinite-dimensional Banach spaces of the same density},
  pdfauthor={Samir Hamad},
  pdfsubject={Isomorphisms of Banach spaces of Lipschitz functions}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\Lip}{\operatorname{Lip}_0}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\onecomp}{\mathrel{\overset{1}{\hookrightarrow}}}
\newcommand{\isocomp}{\mathrel{\overset{c}{\hookrightarrow}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Isomorphisms of spaces of Lipschitz functions]
{{\large\boldmath$\Lip(X)$} and {\large\boldmath$\Lip(Y)$} are isomorphic for
infinite-dimensional Banach spaces of the same density}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{11 December 2026}

\begin{document}
\begin{abstract}
Let $X$ and $Y$ be infinite-dimensional Banach spaces. We prove that
$\Lip(X)$ and $\Lip(Y)$ are linearly isomorphic if and only if $X$ and
$Y$ have the same density. If $\dens Z\le\dens X$, then $Z^*$ is
linearly isometric to a 1-complemented subspace of
$\Lip(X)$. We also deduce that $\F(X)$ has no finite Rademacher cotype.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

All Banach spaces and linear operators are real. For a metric space
$(M,d)$ with a distinguished point $0$, let $\Lip(M)$ be the Banach
space of real-valued Lipschitz functions $f$ on $M$ with $f(0)=0$,
endowed with the norm
\[
             \|f\|_{\Lip(M)}=\|f\|_{\mathrm{Lip}}=\sup_{x\ne y}
                    \frac{|f(x)-f(y)|}{d(x,y)} .
\]
We write $\dens M$ for the least cardinality of a dense
subset of $M$, and $E\simeq F$ if $E$ and $F$ are linearly isomorphic.

Candido and Guzm\'an \cite[Introduction]{CG} observed that no pair
of infinite-dimensional Banach spaces of equal density was known to
have nonisomorphic spaces of Lipschitz functions. Bargetz, K\k akol
and Sobota \cite[Problem~6.6]{BKS} asked explicitly whether such a
pair exists. Our first theorem gives a negative answer.

\begin{theorem}\label{thm:main}
Let $X$ and $Y$ be infinite-dimensional Banach spaces. Then
\[
        \Lip(X)\simeq\Lip(Y)\quad\Longleftrightarrow\quad
                          \dens X=\dens Y .
\]
\end{theorem}

In particular, for every infinite-dimensional separable Banach space $X$,
\begin{equation}\label{eq:classical}
  \Lip(X)\simeq\Lip(\ell_2)\simeq\Lip(\ell_1)
       \simeq\Lip(c_0)\simeq C_1^* ,
\end{equation}
where $C_1$ is Johnson's space \cite{Johnson}. More generally, the
isomorphism class at an infinite density $\kappa$ is that of
$\ell_\infty(\kappa,C_1^*)$.

The necessity of the density condition follows already from the proof
of \cite[Proposition~2]{CaKa}. For the converse there were several
results for particular classes of spaces. Candido, C\'uth and
Doucha \cite[Theorem~3.3]{CCD} proved that for an infinite-dimensional
separable $\mathcal L_p$-space $X$, the space $\Lip(X)$ is isomorphic
to $\Lip(\ell_p)$ for $1\le p<\infty$ and to $\Lip(c_0)$ for $p=\infty$.
Candido and Guzm\'an \cite[Theorem~3]{CG} obtained the corresponding
result at arbitrary density $\kappa$, with $\ell_p(\kappa)$ and
$c_0(\kappa)$ in place of $\ell_p$ and $c_0$. Theorem~\ref{thm:main}
identifies these classes for different values of $p$. In particular,
$\Lip(L_p[0,1])\simeq\Lip(L_q[0,1])$ for $1\le p<q<\infty$,
which answers \cite[Question~5]{CCD}.

For Banach spaces $E$ and $F$, write $E\onecomp F$ if $E$
is linearly isometric to a $1$-complemented subspace of $F$,
and $E\isocomp F$ if $E$ is linearly isomorphic to a
complemented subspace of $F$.
The following result gives the complemented embeddings
needed for Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:dual}
Let $X$ be an infinite-dimensional Banach space and let $Z$ be a
Banach space with $\dens Z\le\dens X$. Then $Z^*\onecomp\Lip(X)$.
In particular, $\Lip(M)\onecomp\Lip(X)$ for every pointed metric
space $M$ with $\dens M\le\dens X$.
\end{theorem}

For example, $\Lip(\ell_2)\onecomp\Lip(X)$ for every
infinite-dimensional $X$. This gives the infinite-dimensional case of
\cite[Question~7]{CCD}. Taking $Z=c_0$ gives a contractively
complemented copy of $\ell_1$ in $\Lip(X)$.

The Lipschitz-free space $\F(M)$ is the closed linear span in
$\Lip(M)^*$ of the evaluations $\delta_x$, $x\in M$. We have
$\delta_0=0$, $\|\delta_x-\delta_y\|=d(x,y)$ and
$\F(M)^*=\Lip(M)$ under the canonical pairing. For every Lipschitz
map $f:M\to E$ into a Banach space with $f(0)=0$, the rule
$\widehat f\delta_x=f(x)$ defines a bounded linear operator
$\widehat f:\F(M)\to E$ with $\|\widehat f\|=\|f\|_{\mathrm{Lip}}$.
We refer to \cite{GK} for these facts. By scalar Lipschitz extension,
$\F(A)$ identifies isometrically with the closed span of the evaluations
on $A$ whenever $0\in A\subset M$.

The isomorphisms in \eqref{eq:classical} need not preserve the
canonical weak-star topologies. For instance, $\F(\ell_2)$ is
complemented in its bidual whereas $\F(\ell_1)$ is not, by the
characterization of C\'uth and Kalenda \cite{CK}. Thus the two
canonical preduals in this example are not isomorphic.

For a nonzero Banach space $V$ and a Banach space $E$ put
\[
 b(V,E)=\inf\big\{\|J\|\,\|T\|\ \big|\
      J:V\longrightarrow E,\ T:E\longrightarrow V,\ TJ=I_V\big\},
\]
where the maps are bounded and linear and $\inf\varnothing=+\infty$.
We obtain $b(C_1,\F(X))=1$ for every infinite-dimensional $X$
in Corollary~\ref{cor:C1}. The main step is the following result.

\begin{theorem}\label{thm:poly}
Let $\dim V=n\ge1$ and $B_V=\co\{\pm v_1,\ldots,\pm v_m\}$.
If $X$ is a Banach space with $\dim X\ge m-n+1$, then for
every $\varepsilon>0$ there exist bounded linear operators
$J:V\to\F(X)$ and $T:\F(X)\to V$ such that
\[
    TJ=I_V
    \qquad\text{and}\qquad
    \|J\|\|T\|<1+\varepsilon,
\]
where $T$ is the linearization of a bounded even Lipschitz
map $f:X\to V$ with $f(0)=0$, and $J(V)\subseteq\F(A)$ for
some finite set $A\subseteq X$ containing $0$.
In particular,
\[
    b(V,\F(X))=1.
\]
\end{theorem}

\section{A scalar function for the linear relations}\label{sec:scalar}

Fix $X,V$ and $v_1,\dots,v_m$ as in Theorem~\ref{thm:poly}.
Write $S:\R^m\to V$ for the map $Se_i=v_i$, let $P$ be the orthogonal
projection of $\R^m$ onto $K=\ker S$, and put $w_i=Pe_i$. Then
\begin{equation}\label{eq:relation}
        \sum_{i=1}^m v_i\otimes w_i=SP=0,
        \qquad (a\otimes u)x=\langle u,x\rangle a .
\end{equation}
Fix orthonormal coordinates on $K$ and write $D=K\oplus_2\R$, $x=(y,s)$ and $k=(0,1)$. Identify $K$ with $K\times\{0\}\subset D$ and set $U=(0,1)^{\dim K}\times(0,1)\subset D$, so that $|U|=1$, where $|\cdot|$ denotes Lebesgue measure.

Choose $e\in S_X$ and $\varphi\in S_{X^*}$ with $\varphi(e)=1$.
Since $\dim K=m-n$, we can choose a linear injection $L:K\to\ker\varphi$.
Define
\[
        I(y,s)=Ly+se,\qquad Qx=(Rx,\varphi(x)),\qquad QI=I_D .
\]
Here $R:X\to K$ extends $Ly+se\mapsto y$ by Hahn--Banach on each
coordinate. We keep $I,Q$ fixed. In particular $Ik=e$ and
$\langle k,Qx\rangle=\varphi(x)$. The case $K=0$ uses the same
notation with $L=R=0$.
For $b=(b_1,\ldots,b_m)\in L^1(U;\R^m)$ define $H:\R^m\to\Lip(X)^*$ by
\begin{equation}\label{eq:vertical}
    \langle Hc,g\rangle=\int_U\langle b(x),c\rangle\,\partial_s(g\circ I)(x)\,dx,
    \qquad c\in\R^m,\quad g\in\Lip(X).
\end{equation}
By Rademacher's theorem, $g\circ I$ is differentiable a.e. on $D$ and its derivatives agree a.e. with its weak derivatives. Since $Ik=e\in S_X$, we have $|\partial_s(g\circ I)|\le\|g\|_{\mathrm{Lip}}$ a.e. on $U$. Hence
\[
    \|Hc\|\le\int_U|\langle b(x),c\rangle|\,dx.
\]
In particular, writing $H_i=He_i$, we obtain $\|H_i\|\le\|b_i\|_{L^1(U)}$ for $1\le i\le m$.

We claim that $H(\R^m)\subseteq\F(X)$. Fix $c\in\R^m$ and put $a(x)=\langle b(x),c\rangle$. Since $a\in L^1(U)$, there exists a sequence $(a_j)\subset C_c^\infty(U)$ converging to $a$ in $L^1(U)$. Consider the Bochner integrals
\[
    \mu_j=-\int_U(\partial_s a_j)(x)\delta_{Ix}\,dx\in\F(X).
\]
Integration by parts yields
\[
    \langle\mu_j-Hc,g\rangle
    =\int_U(a_j(x)-a(x))\,\partial_s(g\circ I)(x)\,dx
\]
for every $g\in\Lip(X)$. Thus $\|\mu_j-Hc\|\le\|a_j-a\|_{L^1(U)}\to0$, and the closedness of $\F(X)$ in $\Lip(X)^*$ gives $Hc\in\F(X)$.

Suppose that $\psi:D\to\R$ is Lipschitz, $\psi(y,s)=s$ for $(y,s)\in D\setminus U$, and
\begin{equation}\label{eq:potential}
    P(b(x))=-\nabla_y\psi(x)\qquad\text{for a.e. }x\in U.
\end{equation}
For $w\in K$, putting $G=g\circ I$ and $u=\psi-s$, we have
\[
 \langle Hw,g\rangle
 =-\int_U\partial_w u\,\partial_s G\,dx
 =-\int_U\partial_s u\,\partial_w G\,dx .
\]
For the first equality use $Pw=w$ and \eqref{eq:potential}.
For the second, mollify the compactly supported function $u$ on $D$.
For each smooth approximant $u_j$ we have
\[
   \int_D\partial_w u_j\,\partial_s G\,dx
   =-\int_D G\,\partial_s\partial_w u_j\,dx
   =\int_D\partial_s u_j\,\partial_w G\,dx .
\]
Pass to the limit using $\nabla u_j\to\nabla u$ in $L^1(D)$ and
$\nabla G\in L^\infty(D)$. We can now restrict both integrals to $U$
because $\nabla u=0$ a.e. off $U$.
Since $|\partial_w G|\le\|g\|_{\mathrm{Lip}}\|Lw\|$, we obtain
\begin{equation}\label{eq:small}
              \|Hw\|\le\|Lw\|\int_U|\partial_s\psi-1|\,dx.
\end{equation}
Since $K=\ker S$, the preceding estimate gives
\[
    \|H|_{\ker S}\|\le\|L\|\int_U|\partial_s\psi(x)-1|\,dx.
\]
Our aim is to construct a linear operator $J:V\to\F(X)$ by prescribing its values on the generators $v_1,\ldots,v_m$. Since these need not be linearly independent, we must ensure that $\sum_{i=1}^m c_iv_i=0$ implies $\sum_{i=1}^m c_iJv_i=0$. To this end, for $r>0$ we set
\[
    Jv_i=r^{-1}H(e_i-w_i),\qquad 1\le i\le m.
\]
Indeed, if $\sum_{i=1}^m c_iv_i=0$, then $c\in K$ and hence $Pc=c$. Since $w_i=Pe_i$, we obtain
\[
    \sum_{i=1}^m c_iH(e_i-w_i)
    =H(c-Pc)=0,
\]
so that $J$ is well defined.

Let $W$ be a finite-dimensional Banach space. Starting with an operator $M_0\in\mathcal L(D,W)$ of weight one, we may replace an operator $M$ of weight $p$ by two operators $M_1,M_2\in\mathcal L(D,W)$ of weights $p\lambda$ and $p(1-\lambda)$, respectively, provided that
\[
    M=\lambda M_1+(1-\lambda)M_2,\qquad
    M_1-M_2=a\otimes u,
\]
where $0<\lambda<1$, $a\in W$ and $u\in S_D$. The operators remaining after finitely many such replacements are called the leaves of the construction.

\begin{lemma}\label{lem:gradient}
Start with $M_0:D\to W$ of weight one, where $W$ is finite dimensional.
Let the leaves be $(p_j,M_j)$. For every $\eta>0$ there is a Lipschitz
map $F:D\to W$, equal to $M_0x$ off $U$, and disjoint open sets
$O_j\subset U$ such that
\[
 DF=M_j\ \text{a.e. on }O_j,\qquad
 \sum_j\big||O_j|-p_j\big|<\eta .
\]
Almost everywhere in $U$, $DF$ is within $\eta$ of the convex hull of
the leaf matrices in operator norm.
\end{lemma}

\begin{proof}
We construct $F$ inductively along the given finite sequence of replacements. At each step we associate with each operator $M$ in the current family an open set $O\subseteq U$ such that $DF(x)=M$ for a.e. $x\in O$. These open sets will be pairwise disjoint.

Initially, we set $F(x)=M_0x$ for every $x\in D$ and associate $U$ with $M_0$.

Suppose that an operator $M$ with associated open set $O$ is replaced by $M_1$ and $M_2$, where
\[
    M=\lambda M_1+(1-\lambda)M_2,\qquad M_1-M_2=a\otimes u.
\]
We shall modify $F$ on $O$ and construct two disjoint open subsets $O_1,O_2\subseteq O$ on which the derivative of the modified map agrees a.e. with $M_1$ and $M_2$, respectively.

Let $h:\R\to\R$ be the continuous $1$-periodic function defined on $[0,1]$ by
\[
    h(t)=
    \begin{cases}
        (1-\lambda)t, & 0\le t\le\lambda,\\
        \lambda(1-t), & \lambda\le t\le1.
    \end{cases}
\]
For $\gamma>0$ and $\ell\in\N$, put
\[
    \alpha(x)=\ell^{-1}h(\ell\langle u,x\rangle),
    \qquad
    \beta(x)=\gamma\operatorname{dist}(x,D\setminus O)
\]
and define
\[
    \widetilde F(x)=F(x)+a\min\{\alpha(x),\beta(x)\}.
\]
Both $\alpha$ and $\beta$ are nonnegative Lipschitz functions. Since $\beta$ vanishes outside $O$, the map $\widetilde F$ is Lipschitz and agrees with $F$ on $D\setminus O$.

Define the disjoint open sets
\begin{align*}
    O_1&=\{x\in O:\alpha(x)<\beta(x),\
    \ell\langle u,x\rangle\in\mathbb Z+(0,\lambda)\},\\
    O_2&=\{x\in O:\alpha(x)<\beta(x),\
    \ell\langle u,x\rangle\in\mathbb Z+(\lambda,1)\}.
\end{align*}
On $O_1\cup O_2$ we have $\widetilde F=F+a\alpha$. By the chain rule,
\[
    \nabla\alpha(x)=h'(\ell\langle u,x\rangle)u.
\]
Consequently,
\[
    D\widetilde F(x)=
    \begin{cases}
        M+(1-\lambda)a\otimes u=M_1
        &\text{for a.e. }x\in O_1,\\
        M-\lambda a\otimes u=M_2
        &\text{for a.e. }x\in O_2.
    \end{cases}
\]

On the set $\{\beta<\alpha\}\cap O$ we have $\widetilde F=F+a\beta$. Since $\beta$ is $\gamma$-Lipschitz, it follows that
\[
    \|D\widetilde F(x)-M\|
    =\|a\otimes\nabla\beta(x)\|
    \le\gamma\|a\|
\]
for a.e. $x$ in this set. The same estimate holds a.e. on $\{\alpha=\beta\}\cap O$, since the nonnegative Lipschitz function $\beta-\min\{\alpha,\beta\}$ has derivative zero at every point of differentiability at which it vanishes. The remaining points lie in a countable union of hyperplanes and hence form a null set. Thus
\[
    \|D\widetilde F(x)-M\|\le\gamma\|a\|
    \quad\text{for a.e. }x\in O\setminus(O_1\cup O_2).
\]

We now replace $F$ by $\widetilde F$ and associate $O_1$ and $O_2$ with $M_1$ and $M_2$, respectively. All other associated open sets remain unchanged.

Choose $\gamma>0$ such that $\gamma\|a\|<\eta$. Apart from the null set
\[
    \{x\in D:\ell\langle u,x\rangle\in\mathbb Z\cup(\mathbb Z+\lambda)\},
\]
every $x\in O\setminus(O_1\cup O_2)$ satisfies $\beta(x)\le\alpha(x)$ and hence
\[
    \operatorname{dist}(x,D\setminus O)\le\frac{\|h\|_\infty}{\ell\gamma}.
\]
Since $O$ is open and bounded, it follows that $|O\setminus(O_1\cup O_2)|\to0$ as $\ell\to\infty$.

We next show that $|O_1|\to\lambda|O|$ and $|O_2|\to(1-\lambda)|O|$. For $z\in u^\perp$ put $O_z=\{t\in\R:z+tu\in O\}$. For every bounded interval $I\subset\R$ we have
\[
    \left|\big|\{t\in I:\ell t\in\mathbb Z+(0,\lambda)\}\big|-\lambda|I|\right|\le\frac{2}{\ell},
\]
since at most two periods are incomplete. As $O_z$ is a countable disjoint union of bounded open intervals, dominated convergence gives
\[
    |\{t\in O_z:\ell t\in\mathbb Z+(0,\lambda)\}|\longrightarrow\lambda|O_z|.
\]
Integrating over $z\in u^\perp$ and applying Fubini's theorem and dominated convergence, we obtain
\[
    |\{x\in O:\ell\langle u,x\rangle\in\mathbb Z+(0,\lambda)\}|
    \longrightarrow\lambda|O|.
\]
Since $|O\setminus(O_1\cup O_2)|\to0$, we conclude that $|O_1|\to\lambda|O|$ and consequently $|O_2|\to(1-\lambda)|O|$.

Let $N$ be the total number of replacements. At each step choose $\ell$ sufficiently large that
\[
    \big||O_1|-\lambda|O|\big|+\big||O_2|-(1-\lambda)|O|\big|
    <\frac{\eta}{N+1}.
\]
If $p$ is the weight of $M$, then
\begin{align*}
    \big||O_1|-\lambda p\big|+\big||O_2|-(1-\lambda)p\big|
    &\le \big||O_1|-\lambda|O|\big|+\big||O_2|-(1-\lambda)|O|\big|\\
    &\quad+\lambda\big||O|-p\big|+(1-\lambda)\big||O|-p\big|\\
    &<\frac{\eta}{N+1}+\big||O|-p\big|.
\end{align*}
Since $|U|=1$, induction on the number of replacements yields
\[
    \sum_j\big||O_j|-p_j\big|\le\frac{N\eta}{N+1}<\eta.
\]

It remains to estimate the distance of $DF(x)$ from $\co\{M_j\}_j$. At each replacement we have
\[
    \|D\widetilde F(x)-M\|<\eta
    \qquad\text{for a.e. }x\in O\setminus(O_1\cup O_2).
\]
Every subsequent perturbation vanishes on $O\setminus(O_1\cup O_2)$, as does its derivative a.e. there. Hence the same estimate holds for the final map $F$. Since each replacement expresses $M$ as a convex combination of $M_1$ and $M_2$, every operator occurring in the construction belongs to $\co\{M_j\}_j$. Consequently,
\[
    \operatorname{dist}\bigl(DF(x),\co\{M_j\}_j\bigr)<\eta
    \qquad\text{for a.e. }x\in U.
\]
\end{proof}

We identify $(A,\xi)\in\mathcal L(D,V)\times D$ with the operator $x\mapsto(Ax,\langle\xi,x\rangle)$ from $D$ to $V\oplus_\infty\R$. Recall that $Q:X\to D$ was defined at the beginning of Section~\ref{sec:scalar} by $Qx=(Rx,\varphi(x))$ and satisfies $QI=I_D$.

\begin{lemma}\label{lem:construction}
For every integer $r\ge2$ there exist Lipschitz maps $f:D\to V$ and $\psi:D\to\R$ satisfying $f(y,s)=0$ and $\psi(y,s)=s$ for $(y,s)\in D\setminus U$, and $b\in L^1(U;\R^m)$ satisfying \eqref{eq:potential}, such that
\begin{align}
    \int_U|\partial_s\psi-1|\,dx&\le3, \label{eq:psi}\\
    \operatorname*{ess\,sup}_{x\in D}\|Df(x)\circ Q\|_{\mathcal L(X,V)}
    &\le 1+\frac{C}{r}, \label{eq:operator}\\
    \int_U|b_i|\,dx&\le r+1,\qquad
    \left\|\int_U b_i\,\partial_s f\,dx-rv_i\right\|\le1
    \quad(1\le i\le m). \label{eq:estimate}
\end{align}
One may take $C=(m+3)\|Q\|$, independently of $r$.
\end{lemma}
\begin{proof}
Put $t=1/r$. We apply the construction preceding Lemma~\ref{lem:gradient} with $W=V\oplus_\infty\R$ and initial operator $M_0:D\to W$ given by $M_0(y,s)=(0,s)$. We identify each pair $(A,\xi)\in\mathcal L(D,V)\times D$ with the operator $x\mapsto(Ax,\langle\xi,x\rangle)$. In particular, $M_0=(0,k)$.

We construct a finite binary tree of operators, starting with $M_0$ of weight one. For each $i=1,\ldots,m$ we perform two successive replacements as follows.

Suppose that the operator to be replaced is $M=(A,qk)$ of weight $p$, where $Ak=0$ and $pq=1$. These conditions hold initially with $A=0$ and $p=q=1$. Define
\begin{align*}
    M_i^+&=\bigl(A+v_i\otimes(k+2tw_i),-2qtw_i\bigr),\\
    M_i^-&=\bigl(A-v_i\otimes k,2qtw_i\bigr),\\
    M_i^0&=\bigl(A-tv_i\otimes w_i,2qk\bigr).
\end{align*}
We claim that $(p,M)$ can be replaced by
\[
    \left(\frac p4,M_i^+\right),\qquad
    \left(\frac p4,M_i^-\right),\qquad
    \left(\frac p2,M_i^0\right)
\]
through two successive replacements of the form described above.

Indeed, put $N_i=\frac13 M_i^-+\frac23 M_i^0$. A direct computation gives
\[
    M=\frac14 M_i^++\frac34 N_i,\qquad
    M_i^+-N_i=\frac43(v_i,-q)\otimes(k+2tw_i).
\]
Thus we may first replace $(p,M)$ by $(p/4,M_i^+)$ and $(3p/4,N_i)$. Moreover,
\[
    N_i=\frac13 M_i^-+\frac23 M_i^0,\qquad
    M_i^--M_i^0=(-v_i,-2q)\otimes(k-tw_i).
\]
Hence we may replace $(3p/4,N_i)$ by $(p/4,M_i^-)$ and $(p/2,M_i^0)$. Both replacements are admissible. Indeed, $k+2tw_i$ and $k-tw_i$ are nonzero since $w_i\perp k$, and the second factor in each tensor can be normalized using
\[
    a\otimes u=(\|u\|a)\otimes\frac{u}{\|u\|}\qquad(u\ne0).
\]

We retain $M_i^+$ and $M_i^-$ as leaves and assign to them the respective vectors
\[
    \beta_i^+=2qt e_i,\qquad \beta_i^-=-2qt e_i.
\]
Writing $A'=A-tv_i\otimes w_i$, $q'=2q$ and $p'=p/2$, we have $M_i^0=(A',q'k)$ with $A'k=0$ and $p'q'=1$, since $w_i\perp k$. Thus, for $i<m$, we may apply the same two replacements to $M_i^0$ with index $i+1$ and parameters $(A',p',q')$, obtaining
\[
    \left(\frac{p'}4,M_{i+1}^+\right),\qquad
    \left(\frac{p'}4,M_{i+1}^-\right),\qquad
    \left(\frac{p'}2,M_{i+1}^0\right).
\]
We call one traversal of the indices $i=1,\ldots,m$ a round. If a round starts with $(0,q_0k)$ of weight $1/q_0$, then induction on $i$ gives
\[
    M_i^0=\left(-t\sum_{\nu=1}^i v_\nu\otimes w_\nu,\,2^i q_0k\right)
    \qquad\text{of weight }\frac{1}{2^i q_0}.
\]
In particular, by \eqref{eq:relation},
\[
    M_m^0=\left(-t\sum_{\nu=1}^m v_\nu\otimes w_\nu,\,2^m q_0k\right)
    =(0,2^m q_0k).
\]
We perform $r^2$ rounds in total, starting with $q_0=1$ in the first round. Each subsequent round starts with the preceding $M_m^0$ of weight $1/(2^m q_0)$, to which we apply the two replacements with index $1$. After the last round, we retain $M_m^0$ as a leaf and assign to it the zero vector in $\R^m$.

Each of the $mr^2$ pairs of replacements gives two leaves, and the remaining operator gives one more. Thus the tree has $N=2mr^2+1$ leaves. Denote them by $(p_j,M_j)_{j=1}^N$, where $M_j=(A_j,\xi_j)$, and let $\beta_j\in\R^m$ be the vector assigned to $M_j$. Write $\beta_{j,i}=\langle\beta_j,e_i\rangle$. We first establish the identities
\begin{equation}\label{eq:weighted}
    \sum_{j=1}^N p_j|\beta_{j,i}|=r,\qquad
    \sum_{j=1}^N p_j\beta_{j,i}A_jk=rv_i
    \qquad(1\le i\le m).
\end{equation}
Indeed, fix $i\in\{1,\ldots,m\}$. Whenever we perform the two replacements corresponding to $i$, the first components of $M_i^+$ and $M_i^-$ satisfy
\[
    (A+v_i\otimes(k+2tw_i))k=v_i,\qquad
    (A-v_i\otimes k)k=-v_i,
\]
since $Ak=0$ and $w_i\perp k$. The vectors assigned to these two leaves are $\beta_i^+=2qt e_i$ and $\beta_i^-=-2qt e_i$, respectively, and both leaves have weight $p/4$. Their contributions to the two sums in \eqref{eq:weighted} are therefore
\[
    \frac p4\,2qt+\frac p4\,2qt=t
\]
and
\[
    \frac p4\,2qt\,v_i+\frac p4\,(-2qt)(-v_i)=tv_i,
\]
respectively, since $pq=1$. All leaves corresponding to indices other than $i$ have $\beta_{j,i}=0$. As the pair of replacements corresponding to $i$ is performed exactly $r^2$ times, \eqref{eq:weighted} follows from $r^2t=r$.

Moreover, each replacement preserves the weighted sum of the operators. Consequently,
\[
    \sum_{j=1}^N p_jM_j=M_0,\qquad
    \sum_{j=1}^N p_j\xi_j=k.
\]
Since $\langle\xi_j,k\rangle\ge0$ for every $j$ and $\sum_{j=1}^N p_j=1$, we obtain
\begin{equation}\label{eq:weightedpsi}
    \sum_{j=1}^N p_j|\langle\xi_j,k\rangle-1|
    \le\sum_{j=1}^N p_j(\langle\xi_j,k\rangle+1)=2.
\end{equation}

We next estimate $\|A_j\circ Q\|$. Immediately before the two replacements corresponding to $i$, we have
\[
    A=-t\sum_{\nu=1}^{i-1}v_\nu\otimes w_\nu,
\]
and hence $\|A\|\le mt$, since $\|v_\nu\|\le1$ and $\|w_\nu\|\le1$. Furthermore, for every $x\in X$,
\[
    (v_i\otimes k)Qx=\langle k,Qx\rangle v_i
    =\varphi(x)v_i,
\]
so that $\|(v_i\otimes k)\circ Q\|\le1$. It follows that
\begin{align*}
    \|(A+v_i\otimes(k+2tw_i))\circ Q\|
    &\le mt\|Q\|+1+2t\|Q\|,\\
    \|(A-v_i\otimes k)\circ Q\|
    &\le mt\|Q\|+1.
\end{align*}
Since the first component of the last remaining leaf is zero, we conclude that
\begin{equation}\label{eq:leafbound}
    \|A_j\circ Q\|\le1+(m+2)t\|Q\|
    \qquad(1\le j\le N).
\end{equation}

Having fixed the above finite family of leaves, put
\[
    B=1+\max_{1\le j\le N}\{\|M_j\|,\|\beta_j\|\}
\]
and choose $\eta>0$ such that $\eta<t$ and $4B^2\eta<1$. By Lemma~\ref{lem:gradient}, there exist a Lipschitz map $F=(f,\psi):D\to V\oplus_\infty\R$ and pairwise disjoint open sets $O_1,\ldots,O_N\subseteq U$ such that $F(y,s)=(0,s)$ for $(y,s)\in D\setminus U$,
\[
    DF(x)=M_j\quad\text{for a.e. }x\in O_j,\qquad
    \sum_{j=1}^N\big||O_j|-p_j\big|<\eta,
\]
and
\[
    \operatorname{dist}\bigl(DF(x),\co\{M_1,\ldots,M_N\}\bigr)<\eta
    \qquad\text{for a.e. }x\in U.
\]
In particular, $Df(x)=A_j$ and $\nabla\psi(x)=\xi_j$ for a.e. $x\in O_j$. Put $E=U\setminus\bigcup_{j=1}^N O_j$. Since $|U|=\sum_{j=1}^N p_j=1$, we have
\[
    |E|=1-\sum_{j=1}^N|O_j|
    \le\sum_{j=1}^N\big||O_j|-p_j\big|<\eta.
\]
Define $b:U\to\R^m$ a.e. by
\[
    b(x)=
    \begin{cases}
        \beta_j,&x\in O_j,\quad 1\le j\le N,\\
        -\nabla_y\psi(x),&x\in E.
    \end{cases}
\]
By the choice of the vectors assigned to the leaves and the identity $Pe_i=w_i$, we have
\[
    P\beta_j=-(\xi_j-\langle\xi_j,k\rangle k)
    \qquad(1\le j\le N).
\]
Thus $P(b(x))=-\nabla_y\psi(x)$ a.e. on each $O_j$. The same identity holds a.e. on $E$, since $\nabla_y\psi(x)\in K$ and $P|_K=I_K$. This proves \eqref{eq:potential}.

By \eqref{eq:leafbound} and the convexity of the operator norm, for a.e. $x\in U$ we have
\[
    \|Df(x)\circ Q\|
    \le\max_{1\le j\le N}\|A_j\circ Q\|+\eta\|Q\|
    \le1+(m+3)t\|Q\|.
\]
Since $Df=0$ a.e. on $D\setminus U$, this proves \eqref{eq:operator} with $C=(m+3)\|Q\|$.

It remains to prove \eqref{eq:psi} and \eqref{eq:estimate}. By the definition of $B$ and the choice of $\eta$, we have $\|DF(x)\|\le B$ and $\|b(x)\|\le B$ a.e. on $U$. In particular, $b\in L^1(U;\R^m)$. Using \eqref{eq:weightedpsi}, we obtain
\begin{align*}
    \int_U|\partial_s\psi(x)-1|\,dx
    &=\sum_{j=1}^N|O_j|\,|\langle\xi_j,k\rangle-1|
      +\int_E|\partial_s\psi(x)-1|\,dx\\
    &\le2+2B\sum_{j=1}^N\big||O_j|-p_j\big|+2B|E|\\
    &\le2+4B\eta<3.
\end{align*}
Similarly, by \eqref{eq:weighted},
\begin{align*}
    \int_U|b_i(x)|\,dx
    &=\sum_{j=1}^N|O_j|\,|\beta_{j,i}|+\int_E|b_i(x)|\,dx\\
    &\le r+B\sum_{j=1}^N\big||O_j|-p_j\big|+B|E|\\
    &\le r+2B\eta<r+1.
\end{align*}
Finally, since $\partial_s f(x)=A_jk$ for a.e. $x\in O_j$, the second identity in \eqref{eq:weighted} gives
\begin{align*}
    \left\|\int_U b_i(x)\partial_s f(x)\,dx-rv_i\right\|
    &\le\sum_{j=1}^N\big||O_j|-p_j\big|\,|\beta_{j,i}|\,\|A_jk\|
      +\int_E|b_i(x)|\,\|\partial_s f(x)\|\,dx\\
    &\le B^2\sum_{j=1}^N\big||O_j|-p_j\big|+B^2|E|\\
    &\le2B^2\eta<1.
\end{align*}
This completes the proof.

\end{proof}

We will use two elementary facts repeatedly. If $J:V\to E$,
$T:E\to V$ and $\|TJ-I_V\|=\theta<1$, then
\begin{equation}\label{eq:correct}
 J'=J(TJ)^{-1},\qquad TJ'=I_V,\qquad
 \|J'\|\le\|J\|/(1-\theta)
\end{equation}
by the Neumann series. Also, for finite-dimensional $V$, approximating
$J$ on a basis approximates it in norm. Indeed, for a basis $(u_i)$
with coordinate functionals $(u_i^*)$,
$\|J-\widetilde J\|\le\sum_i\|u_i^*\|\|(J-\widetilde J)u_i\|$.
Thus whenever $E=\F(M)$ we can replace $J$ in an exact factorization
by a finitely supported map at arbitrarily small extra cost, by
approximating the basis images by finite sums of evaluations and
applying \eqref{eq:correct} with $T$ unchanged.

\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Use the functions of Lemma~\ref{lem:construction} and define
\[
  h(x)=f(Qx)+f(-Qx),\qquad T=\widehat h,\qquad
  JS=r^{-1}H(I_{\R^m}-P).
\]
The last formula defines $J$ uniquely, as $S$ is onto with kernel $K$.
The map $h$ is bounded, even and zero at zero. Put $f_e(z)=f(z)+f(-z)$.
As $U$ and $-U$ are disjoint, $\|Df_e(z)Q\|\le1+C/r$ a.e. on $D$.
The bound persists after convolution on $D$ with a nonnegative smooth
approximate identity. Integrating the smooth derivatives along the
segment from $Qx$ to $Qx'$ and passing to the limit gives
$\|h(x)-h(x')\|\le(1+C/r)\|x-x'\|$. Thus $\|T\|\le1+C/r$.

For $v^*\in V^*$, $T^*v^*=v^*\circ h$ by evaluation on $\delta_x$.
Since $h(Iz)=f(z)$ on $U$, formula \eqref{eq:vertical} gives
\[
 v^*(THe_i)=\int_U b_i\,\partial_s(v^*\circ f)\,dx
            =v^*\left(\int_U b_i\,\partial_s f\,dx\right).
\]
Thus \eqref{eq:estimate} bounds both $\|He_i\|$ and $\|THe_i-rv_i\|$.
By \eqref{eq:small} and \eqref{eq:psi}, $\|Hw_i\|\le3\|L\|$.
Consequently
\[
 \|Jv_i\|\le\frac{r+1+3\|L\|}{r},\qquad
 \|TJv_i-v_i\|\le\frac{1+3(1+C/r)\|L\|}{r}.
\]
The norm of a linear map on $V$ is the maximum of its norms on
the $v_i$, by the convex hull hypothesis. Hence $\|TJ-I_V\|\to0$
and $\limsup_r\|T\|\|J\|\le1$. Correcting by \eqref{eq:correct}
and then taking finite support as above gives the assertion, since
any exact factorization has product of norms at least one.
\end{proof}

\begin{proposition}\label{prop:all}
If $X$ is infinite dimensional, $V$ is nonzero and finite dimensional
and $\varepsilon>0$, there exist $j:V\to\F(X)$ with finite support
and a bounded pointed contraction $g:X\to V$ such that
$\widehat g j=I_V$ and $\|j\|\le1+\varepsilon$.
\end{proposition}

\begin{proof}
For $0<\rho<1$ let $B$ be the symmetric convex hull of a finite
$\rho$-net in $S_V$. Every norm-one functional takes a value at least
$1-\rho$ on that net by evaluating near a maximizer. Separation gives
$(1-\rho)B_V\subset B\subset B_V$. Apply Theorem~\ref{thm:poly} to
the norm with ball $B$, and rescale the two maps inversely to give
the return map norm one and the first map norm at most $1+\rho$.
In the original norm the return map remains contractive and the
first norm is at most $(1+\rho)/(1-\rho)$. Take $\rho$ small enough.
\end{proof}

\section{Placing finite-dimensional spaces in disjoint balls}
\label{sec:blocks}

We adopt the definition of porosity used in \cite[Definition~2.1]{Aliaga}. A subset $M\subseteq X$ is called \emph{porous} if there exists $\lambda\in(0,1)$ such that for every $x\in X$ and every $r>0$ there is $y\in X$ satisfying
\[
    B(y,\lambda r)\subseteq B(x,r)\setminus M.
\]
 Clearly, $X$ is non-porous in itself. More generally, every relatively dense subset $N\subseteq X$ is non-porous, since every ball of radius greater than $\sup_{x\in X}d(x,N)$ intersects $N$.

\begin{lemma}\label{lem:packing}
Let $X$ be infinite dimensional of density $\kappa$, let $M\subset X$
be non-porous with base point $o\in M$, and let $|I|\le\kappa$.
Given nonzero finite-dimensional spaces $V_i$ and bounded positive
numbers $\varepsilon_i$ for $i\in I$, set
$E=(\bigoplus_{i\in I}V_i)_{\ell_1}$. There exist
\[
 J:E\to\F(M),\qquad T:\F(M)\to E,\qquad
 TJ=I_E,\qquad \|T\|\le1,\quad \|J|_{V_i}\|\le1+\varepsilon_i .
\]
\end{lemma}

\begin{proof}
Write $\iota_i:V_i\to E$ for the inclusion. For each $i$ choose
$0<\delta_i<1$ so that
\[
        (1+\delta_i)(1+2\delta_i)/(1-\delta_i)\le1+\varepsilon_i .
\]
Use Proposition~\ref{prop:all} with error $\delta_i$ to get $j_i,g_i$.
Let $A_i$ be a finite support of $j_i$ containing zero. We may
make $g_i$ vanish outside a bounded ball at cost $\delta_i$.
In fact, with $M_i=\sup_X\|g_i\|>0$ put
\[
 h_i(x)=\max\{0,1-\delta_i\,d(x,A_i)/M_i\}\,g_i(x).
\]
The scalar factor has Lipschitz constant at most $\delta_i/M_i$,
so $\|h_i\|_{\mathrm{Lip}}\le1+\delta_i$ by the product estimate.
We have $h_i=g_i$ on $A_i$, whence $\widehat h_i j_i=I_{V_i}$.
Choose $d_i>0$ with $A_i$ and the support of $h_i$ in the open
ball of radius $d_i$ about zero.

By \cite[Proposition~2.6]{Aliaga}, applied to the complete geodesic
space $X$, after discarding an initial segment we have a sequence
of pairwise disjoint closed balls $B(a_l,R_l)$ such that
$M\cap B(a_l,R_l)$ is $\alpha_lR_l$-dense in $B(a_l,R_l)$, with
$\alpha_l\to0$. Discard the one containing $o$ if necessary.
For $M=X$ one can simply use unit balls with centers $o+3le$
along a fixed unit vector $e$ and take $\alpha_l=0$.

Choose unit vectors $(z_i)_{i\in I}$ at pairwise distances greater
than $1/2$. Indeed, well order $I$ in its initial cardinal order and
apply Riesz's lemma to the closed span of the earlier vectors.
That span is finite dimensional at a finite stage, and at an infinite
stage its rational span of generators is dense and has cardinality
less than $\kappa$. Thus it is always proper. For each $l$ the balls
\[
       B_{i,l}=B(c_{i,l},R_l/8),\qquad c_{i,l}=a_l+(R_l/2)z_i ,
\]
are disjoint and lie inside $B(a_l,R_l)$. These choices give each
$i$ a sequence of balls disjoint from all the others.

Fix $i$ and abbreviate $c=c_{i,l}$ and $\sigma=R_l/(8d_i)$.
For every $x\in A_i$, we have
\[
    \|c+\sigma x-a_\ell\|
    \le\|c-a_\ell\|+\sigma\|x\|
    <\frac{R_\ell}{2}+\frac{R_\ell}{8}
    =\frac{5R_\ell}{8}.
\]
Thus $c+\sigma x\in B(a_\ell,R_\ell)$. Since $M\cap B(a_\ell,R_\ell)$ is $\alpha_\ell R_\ell$-dense in $B(a_\ell,R_\ell)$, we may choose $p_\ell(x)\in M\cap B(a_\ell,R_\ell)$ such that
\[
    \|p_\ell(x)-c-\sigma x\|\le\alpha_\ell R_\ell.
\] 
Then
\[
           u_l(x)=\frac{p_l(x)-c}{\sigma},\qquad
           \|u_l(x)-x\|\le 8d_i\alpha_l .
\]
Since $\max_{x\in A_i}\|x\|<d_i$ and $\alpha_\ell\to0$, we have
\[
    \max_{x\in A_i}\|p_\ell(x)-c\|
    \le R_\ell\left(\alpha_\ell+
    \frac{\max_{x\in A_i}\|x\|}{8d_i}\right)
    <\frac{R_\ell}{8}
\]
for all sufficiently large $\ell$. Thus $p_\ell(A_i)\subseteq B_{i,\ell}$. On $\F(A_i)$ set
\[
       D_l\delta_x=\frac{\delta_{p_l(x)}-\delta_{p_l(0)}}{\sigma}
          \ \in\F(M),\qquad
       U_l\delta_x=\frac{h_i(u_l(x))-h_i(u_l(0))}{1+\delta_i}
          \ \in V_i .
\]
Since $A_i$ is finite, both maps $x\mapsto D_\ell\delta_x$ and $x\mapsto U_\ell\delta_x$ are Lipschitz and vanish at $0$. Hence they extend uniquely to bounded linear operators
\[
    D_\ell:\F(A_i)\to\F(M),\qquad U_\ell:\F(A_i)\to V_i.
\]
The set $A_i$ has at least two points since $V_i\ne0$.
Write $d=\min_{x,y\in A_i,\ x\ne y}\|x-y\|>0$. We have
\[
 \|D_l\|\le1+16d_i\alpha_l/d,\qquad
 (1+\delta_i)U_lj_i\longrightarrow I_{V_i}
                     \quad\text{in operator norm}.
\]
Indeed, $\|D_l(\delta_x-\delta_y)\|=\|u_l(x)-u_l(y)\|$ is at
most $\|x-y\|+16d_i\alpha_l$ by the triangle inequality. Dividing by
$\|x-y\|\ge d$ proofs the first claim. For the second claim,
$(1+\delta_i)U_l\delta_x\to h_i(x)$ since $u_l(0)\to0$.
Since the evaluations $\delta_x$, $x\in A_i\setminus\{0\}$, form a basis of the finite-dimensional space $\F(A_i)$, convergence on these vectors implies convergence in operator norm. Hence
\[
    \|(1+\delta_i)U_\ell-\widehat h_i|_{\F(A_i)}\|\longrightarrow0.
\]
Using $\widehat h_i j_i=I_{V_i}$, we obtain
\[
    \|(1+\delta_i)U_\ell j_i-I_{V_i}\|
    \le\|(1+\delta_i)U_\ell-\widehat h_i|_{\F(A_i)}\|\,\|j_i\|
    \longrightarrow0.
\]
Since $\|j_i\|\le1+\delta_i$ and $\limsup_{\ell\to\infty}\|D_\ell\|\le1$, we may choose $\ell=\ell(i)$ sufficiently large that
\[
    \|D_\ell j_i\|\le1+2\delta_i
    \qquad\text{and}\qquad
    \|(1+\delta_i)U_\ell j_i-I_{V_i}\|\le\delta_i.
\]

On each selected ball, with its own $c,\sigma$, put
\[
          G(x)=\frac{\sigma}{1+\delta_i}\,
                        \iota_i h_i\big((x-c)/\sigma\big),
\]
and put $G=0$ elsewhere in $X$. Each piece is contractive and
vanishes on its boundary. Let $x\in B_{i,\ell(i)}$ and $y\in B_{j,\ell(j)}$ with $i\ne j$. Since the two balls are convex and disjoint, there exist $0\le s<t\le1$ such that
\[
    z=x+s(y-x)\in\partial B_{i,\ell(i)},\qquad
    w=x+t(y-x)\in\partial B_{j,\ell(j)}.
\]
Since $G(z)=G(w)=0$ and the restriction of $G$ to each ball is contractive, we obtain
\begin{align*}
    \|G(x)-G(y)\|
    &\le\|G(x)-G(z)\|+\|G(w)-G(y)\|\\
    &\le\|x-z\|+\|w-y\|\\
    &=(s+1-t)\|x-y\|\le\|x-y\|.
\end{align*}
If $x\in B_{i,\ell(i)}$ and $y$ lies outside all selected balls, choose $z\in[x,y]\cap\partial B_{i,\ell(i)}$. Then
\[
    \|G(x)-G(y)\|=\|G(x)-G(z)\|
    \le\|x-z\|\le\|x-y\|.
\]
If both points lie outside all selected balls, then $G(x)=G(y)=0$. Hence $\|G\|_{\mathrm{Lip}}\le1$.

Since $o\notin\bigcup_{i\in I}B_{i,\ell(i)}$, we have $G(o)=0$. Hence $G|_M$ admits a linearization $T=\widehat{G|_M}:\F(M)\to E$ with $\|T\|\le1$. For $x\in A_i$
we have
\[
 TD_l\delta_x=\frac{G(p_l(x))-G(p_l(0))}{\sigma}
              =\iota_i U_l\delta_x.
\]
Since $\|(1+\delta_i)U_\ell j_i-I_{V_i}\|\le\delta_i<1$, the Neumann series yields
\[
    \|(U_\ell j_i)^{-1}\|
    \le\frac{1+\delta_i}{1-\delta_i}.
\]
Thus
\[
       J\iota_i=D_lj_i(U_lj_i)^{-1}
       \quad\text{satisfies}\quad TJ\iota_i=\iota_i,\qquad
       \|J\iota_i\|\le\frac{(1+2\delta_i)(1+\delta_i)}{1-\delta_i}.
\]
These maps sum absolutely on $E$ by the uniform bound on the
$\varepsilon_i$. This proves the lemma.
\end{proof}

Let $(E_j)$ be a sequence dense in Banach--Mazur distance among the
nonzero finite-dimensional spaces in each dimension, each member
repeated infinitely often. Following Johnson \cite{Johnson}, put
\[
 C_1=\left(\bigoplus_{j\ge1}E_j\right)_{\ell_1},
 \qquad C_1(\kappa)=\ell_1(\kappa,C_1),\qquad
 W_\kappa=C_1(\kappa)^*=\ell_\infty(\kappa,C_1^*).
\]
In particular $C_1(\aleph_0)$ is isometric to $C_1$ by reindexing.

\begin{corollary}\label{cor:C1}
Under the assumptions on $X,M$ in Lemma~\ref{lem:packing},
\[
                   b(C_1,\F(M))=b(C_1(\kappa),\F(M))=1.
\]
\end{corollary}
\begin{proof}
Fix $\varepsilon>0$. By Lemma~\ref{lem:packing}, applied to the family $(E_j)_{j\in\N}$ with $\varepsilon_j=\varepsilon$ for every $j\in\N$, there exist bounded linear operators
\[
    J:C_1\to\F(M),\qquad T:\F(M)\to C_1
\]
such that $TJ=I_{C_1}$, $\|T\|\le1$ and $\|J\iota_j\|\le1+\varepsilon$, where $\iota_j:E_j\to C_1$ denotes the canonical embedding. For every $v=(v_j)_{j\in\N}\in C_1$ we therefore have
\[
    \|Jv\|
    =\left\|\sum_{j=1}^\infty J\iota_j(v_j)\right\|
    \le\sum_{j=1}^\infty\|J\iota_j(v_j)\|
    \le(1+\varepsilon)\sum_{j=1}^\infty\|v_j\|
    =(1+\varepsilon)\|v\|.
\]
Thus $1\le b(C_1,\F(M))\le1+\varepsilon$. Since $\varepsilon>0$ was arbitrary, we obtain $b(C_1,\F(M))=1$.

The same argument applies to
\[
    C_1(\kappa)=\left(\bigoplus_{(\alpha,j)\in\kappa\times\N}E_j\right)_{\ell_1},
\]
since $|\kappa\times\N|=\kappa$.
\end{proof}

\section{Dual spaces and classification}\label{sec:classification}

\begin{lemma}\label{lem:dual}
Let $\kappa$ be an infinite cardinal. Suppose that a Banach space $B$
satisfies the conclusion of
Lemma~\ref{lem:packing} in place of $\F(M)$ for all families of
cardinality at most $\kappa$. Then $Z^*\onecomp B^*$ whenever
$\dens Z\le\kappa$.
\end{lemma}

\begin{proof}
Assume $Z\ne0$. Let $D_0\subset Z$ be dense of size at most $\kappa$
and fix $0\ne z_0\in D_0$. Consider the directed set
\[
    I=\{(F,r):z_0\in F\subseteq D_0,\ |F|<\infty,\ r\in\N,\ r\ge1\},
\]
ordered by
\[
    (F,r)\preceq(G,s)\quad\Longleftrightarrow\quad
    F\subseteq G\ \text{and}\ r\le s.
\]
There are at most $\kappa$ such pairs.
Set $V_i=\operatorname{span}F$, $\varepsilon_i=1/r$ and use the
hypothesis to obtain $J:E\to B$, $T:B\to E$ as in that lemma.
The summation map $S:E\to Z$, $S((v_i)_i)=\sum_i v_i$, is contractive.

The embedding is $(ST)^*:Z^*\to B^*$. To construct its left inverse,
take an ultrafilter $\mathcal U$ containing all tails of the directed
set, possible since finitely many tails contain a common tail. For $b^*\in B^*$ and $z\in\bigcup_{i\in I}V_i$ define
\[
    (Pb^*)(z)=\lim_{i\to\mathcal U}a_i(z),\qquad
    a_i(z)=
    \begin{cases}
        b^*(J\iota_i z),&z\in V_i,\\
        0,&z\notin V_i.
    \end{cases}
\]
Since $\iota_i$ is defined only on $V_i$, we set $a_i(z)=0$ whenever $z\notin V_i$. This choice does not affect the limit, as $\{i\in I:z\in V_i\}\in\mathcal U$. On a common tail any two given vectors
and their linear combinations lie in $V_i$, so this is linear in
$z$ as well as in $b^*$ separately. Writing $i=(F_i,r_i)$, we have
\[
    |a_i(z)|\le\left(1+\frac1{r_i}\right)\|b^*\|\|z\|.
\]
Since $\{i\in I:r_i\ge n\}\in\mathcal U$ for every $n\in\N$, we have $\lim_{i\to\mathcal U}1/r_i=0$. Consequently,
\[
    |(Pb^*)(z)|=\lim_{i\to\mathcal U}|a_i(z)|
    \le\|b^*\|\|z\|.
\] 
Therefore the limit extends from the dense subspace $\bigcup_i V_i$ to $Z$ with
norm at most $\|b^*\|$. Finally, let $z^*\in Z^*$ and $z\in\bigcup_{i\in I}V_i$. Since $TJ=I_E$, we have $STJ\iota_i z=S\iota_i z=z$ whenever $z\in V_i$. As $\{i\in I:z\in V_i\}\in\mathcal U$, it follows that
\begin{align*}
    (P(ST)^*z^*)(z)
    &=\lim_{i\to\mathcal U}((ST)^*z^*)(J\iota_i z)\\
    &=\lim_{i\to\mathcal U}z^*(STJ\iota_i z)
    =z^*(z).
\end{align*}
Since $\bigcup_{i\in I}V_i$ is dense in $Z$, we conclude that $P(ST)^*=I_{Z^*}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
The lemma applies to $\F(M)$ for every non-porous $M\subset X$,
in particular to $\F(X)$. For any pointed metric space $A$,
$\dens\F(A)\le\max\{\aleph_0,\dens A\}$ by taking the rational
span of evaluations on a dense set. Taking $Z=\F(A)$ gives the
metric assertion.
\end{proof}

We verify that $B=C_1(\kappa)$ satisfies the hypothesis of Lemma~\ref{lem:dual}. Let $(V_i)_{i\in I}$ be a family of nonzero finite-dimensional Banach spaces with $|I|\le\kappa$, let $(\varepsilon_i)_{i\in I}$ be a bounded family of positive numbers and put
\[
    E=\left(\bigoplus_{i\in I}V_i\right)_{\ell_1}.
\]
Recall that
\[
    C_1(\kappa)=\left(\bigoplus_{(\alpha,j)\in\kappa\times\N}E_j\right)_{\ell_1}.
\]
Choose an injection $\alpha:I\to\kappa$. By the Banach--Mazur density of $(E_j)_{j\in\N}$, for each $i\in I$ there exist $j_i\in\N$ and an isomorphism $u_i:V_i\to E_{j_i}$ such that, after rescaling,
\[
    \|u_i\|\le1+\varepsilon_i,\qquad \|u_i^{-1}\|\le1.
\]
Let $\iota_i:V_i\to E$ and $\jmath_{\alpha,j}:E_j\to C_1(\kappa)$ denote the canonical embeddings. Define $J:E\to C_1(\kappa)$ and $T:C_1(\kappa)\to E$ by
\[
    J((v_i)_{i\in I})
    =\sum_{i\in I}\jmath_{\alpha(i),j_i}(u_iv_i),
    \qquad
    T((x_{\alpha,j})_{\alpha,j})
    =(u_i^{-1}x_{\alpha(i),j_i})_{i\in I}.
\]
Since the coordinates $(\alpha(i),j_i)$ are pairwise distinct, we have
\[
    \|Jv\|=\sum_{i\in I}\|u_iv_i\|
    \le(1+\sup_{i\in I}\varepsilon_i)\|v\|
\]
and
\[
    \|Tx\|=\sum_{i\in I}\|u_i^{-1}x_{\alpha(i),j_i}\|
    \le\sum_{i\in I}\|x_{\alpha(i),j_i}\|
    \le\|x\|.
\]
Moreover, $J\iota_i=\jmath_{\alpha(i),j_i}u_i$, so that
$\|J\iota_i\|\le1+\varepsilon_i$, and
\[
    TJ((v_i)_{i\in I})=(u_i^{-1}u_iv_i)_{i\in I}
    =(v_i)_{i\in I}.
\]
Thus $C_1(\kappa)$ satisfies the hypothesis of Lemma~\ref{lem:dual}. Applying that lemma, we obtain
\begin{equation}\label{eq:universal}
    Z^*\onecomp W_\kappa\qquad(\dens Z\le\kappa).
\end{equation}

We shall use Pe{\l}czy\'nski's decomposition method: if $A\isocomp B$, $B\isocomp A$ and $A\simeq\ell_p(\N,A)$ for some $p\in\{1,\infty\}$, then $A\simeq B$.

\begin{corollary}\label{cor:nonporous}
For every infinite-dimensional $X$ of density $\kappa$ and every
non-porous $M\subset X$,
\[
              \Lip(M)\simeq\Lip(X)\simeq W_\kappa .
\]
Each of these spaces is linearly isometric to a contractively
complemented subspace of each of the others. This includes every
relatively dense subset of $X$, in particular every net.
\end{corollary}

\begin{proof}
Since $\dens M\le\dens X=\dens C_1(\kappa)=\kappa$, Lemma~\ref{lem:dual} applies to each of the three preduals with either of the others as $Z$. Since $|\N\times\kappa|=\kappa$, we have
\[
    W_\kappa\cong\ell_\infty(\N,W_\kappa)
\]
isometrically. The conclusion follows from Pe{\l}czy\'nski's decomposition method.
\end{proof}

This answers \cite[Question~2]{Aliaga} for infinite-dimensional $X$
and the questions on nets in \cite[Question~3]{CCD} and
\cite[Question~1]{AM}. It also gives
$\Lip(M)\simeq\ell_\infty(\N,\Lip(M))$, recovering for nets the
answer to \cite[Question~4]{CCD} from \cite[Theorem~3.6]{AM} by duality.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Necessity follows from the proof of \cite[Proposition~2]{CaKa}. For sufficiency, suppose that $\dens X=\dens Y=\kappa$. By Corollary~\ref{cor:nonporous},
\[
    \Lip(X)\simeq W_\kappa\simeq\Lip(Y).
\]
\end{proof}

\section{Consequences}

\begin{corollary}\label{cor:cotype}
For $d_n=2^{n-1}-n+1$ we have $b(\ell_\infty^n,\F(\ell_2^{d_n}))=1$.
If $X$ is infinite dimensional and $M\subset X$ is non-porous,
then $\F(M)$ has no finite Rademacher cotype.
\end{corollary}

\begin{proof}
One representative from each antipodal pair of vertices of the
$n$-cube gives $m=2^{n-1}$ in Theorem~\ref{thm:poly}. For the second assertion, fix $n\in\N$ and apply Lemma~\ref{lem:packing} with $I=\{1\}$, $V_1=\ell_\infty^n$ and $\varepsilon_1=1$. We obtain bounded linear operators
\[
    J:\ell_\infty^n\to\F(M),\qquad T:\F(M)\to\ell_\infty^n
\]
such that $TJ=I_{\ell_\infty^n}$, $\|J\|\le2$ and $\|T\|\le1$. Putting $x_i=Je_i$ for $1\le i\le n$, we obtain
\[
    \|x_i\|\ge\|Tx_i\|=\|e_i\|_\infty=1,
    \qquad
    \left\|\sum_{i=1}^n s_ix_i\right\|
    \le\|J\|\left\|\sum_{i=1}^n s_ie_i\right\|_\infty\le2
\]
for all $s_1,\ldots,s_n\in\{-1,1\}$.
Cotype $q<\infty$ with constant $C$ would give, for independent
uniform signs,
\[
 n^{1/q}\le\left(\sum_i\|x_i\|^q\right)^{1/q}
 \le C\left(\E\left\|\sum_i s_i x_i\right\|^2\right)^{1/2}
 \le 2C
\]
for every $n$, a contradiction.
\end{proof}

See Garc\'ia-Lirola and Grelier \cite[\S5]{GG} for the reduction of
the finite cotype problem to $\F(\ell_2)$. The dimensions $d_n$ grow
with $n$, so this leaves open the question for $\F(\R^2)$.

\begin{corollary}\label{cor:finite}
Let $X$ be infinite dimensional and separable, and let $(A_j)$ be an
increasing sequence of finite subsets containing zero with dense union
in $X$. For each nonzero finite-dimensional $V$,
\[
       \lim_{j\to\infty} b(V,\F(A_j))=1,\qquad
       \left(\bigoplus_{j\ge1}\F(A_j)\right)_{\ell_1}\simeq C_1 .
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:all}, there exist bounded linear operators $J:V\to\F(X)$ and $T:\F(X)\to V$ such that
\[
    TJ=I_V,\qquad \|T\|\le1,\qquad \|J\|\le1+\varepsilon.
\] The increasing
union of the $\F(A_j)$ is dense in $\F(X)$ by continuity of
$x\mapsto\delta_x$. Approximate $J$ on a basis by maps $J_j$ into
$\F(A_j)$. We repeat the correction argument in \eqref{eq:correct}, already used in the proof of Theorem~\ref{thm:poly}. Since $J_j\to J$ in operator norm and $TJ=I_V$, we have
\[
    \|TJ_j-I_V\|=\|T(J_j-J)\|\le\|J_j-J\|\longrightarrow0.
\]
Thus, for all sufficiently large $j$, the operator $TJ_j$ is invertible and the Neumann series yields
\[
    \|(TJ_j)^{-1}\|\le\frac{1}{1-\|T(J_j-J)\|}.
\]
Define
\[
    \widetilde J_j=J_j(TJ_j)^{-1}:V\to\F(A_j),
    \qquad T_j=T|_{\F(A_j)}:\F(A_j)\to V.
\]
Then $T_j\widetilde J_j=I_V$ and $\|T_j\|\le1$. Consequently,
\[
    1\le b(V,\F(A_j))
    \le\|\widetilde J_j\|\|T_j\|
    \le\frac{\|J_j\|}{1-\|T(J_j-J)\|}.
\]
Taking the upper limit as $j\to\infty$, we obtain
\[
    1\le\liminf_{j\to\infty}b(V,\F(A_j))
    \le\limsup_{j\to\infty}b(V,\F(A_j))
    \le\|J\|\le1+\varepsilon.
\]
Since $\varepsilon>0$ was arbitrary, we conclude that
\[
    \lim_{j\to\infty}b(V,\F(A_j))=1.
\]

To prove the second assertion, put
\[
    B=\left(\bigoplus_{j=1}^\infty\F(A_j)\right)_{\ell_1}
    \qquad\text{and recall that}\qquad
    C_1=\left(\bigoplus_{k=1}^\infty E_k\right)_{\ell_1},
\]
where $(E_k)_{k\in\N}$ is the sequence of finite-dimensional Banach spaces introduced in Section~\ref{sec:blocks}.

We first show that $C_1\isocomp B$. By the first assertion,
\[
    \lim_{j\to\infty}b(E_k,\F(A_j))=1
    \qquad(k\in\N).
\]
We may therefore choose a strictly increasing sequence $(j_k)_{k\in\N}$ of positive integers such that $b(E_k,\F(A_{j_k}))<2$ for every $k\in\N$. By the definition of $b$ and rescaling, there exist bounded linear operators
\[
    J_k:E_k\to\F(A_{j_k}),\qquad T_k:\F(A_{j_k})\to E_k
\]
with $T_kJ_k=I_{E_k}$, $\|J_k\|\le1$ and $\|T_k\|\le2$. Let $\iota_j:\F(A_j)\to B$ denote the canonical embedding. Define $J:C_1\to B$ and $T:B\to C_1$ by
\[
    J((x_k)_{k\in\N})=\sum_{k=1}^\infty\iota_{j_k}(J_kx_k),
    \qquad
    T((\mu_j)_{j\in\N})=(T_k\mu_{j_k})_{k\in\N}.
\]
Since the indices $j_k$ are pairwise distinct, we have
\[
    \|Jx\|=\sum_{k=1}^\infty\|J_kx_k\|
    \le\sum_{k=1}^\infty\|x_k\|=\|x\|
\]
and
\[
    \|T\mu\|=\sum_{k=1}^\infty\|T_k\mu_{j_k}\|
    \le2\sum_{k=1}^\infty\|\mu_{j_k}\|\le2\|\mu\|.
\]
Moreover, $TJx=(T_kJ_kx_k)_{k\in\N}=x$, proving that $C_1\isocomp B$.

Conversely, put $I=\{j\in\N:\F(A_j)\ne\{0\}\}$. Since each $\F(A_j)$ is finite dimensional and $(E_k)_{k\in\N}$ is dense in Banach--Mazur distance in each dimension, with each member repeated infinitely often, we may choose an injection $\sigma:I\to\N$ and isomorphisms
\[
    u_j:\F(A_j)\to E_{\sigma(j)}
\]
such that $\|u_j\|\le1$ and $\|u_j^{-1}\|\le2$ for every $j\in I$. Let $\jmath_k:E_k\to C_1$ denote the canonical embedding. Define $U:B\to C_1$ and $V:C_1\to B$ by
\[
    U((\mu_j)_{j\in\N})=\sum_{j\in I}\jmath_{\sigma(j)}(u_j\mu_j),
    \qquad
    (Vx)_j=
    \begin{cases}
        u_j^{-1}x_{\sigma(j)},&j\in I,\\
        0,&j\notin I.
    \end{cases}
\]
As above, $\|U\|\le1$, $\|V\|\le2$ and $VU=I_B$. Hence $B\isocomp C_1$.

Finally, since $C_1\simeq\ell_1(\N,C_1)$, Pe{\l}czy\'nski's decomposition method yields $B\simeq C_1$.
\end{proof}

\begin{corollary}\label{cor:groth}
Let $X$ be infinite dimensional and $M\subset X$ non-porous. There is a contractive surjection $\Lip(M)\to\ell_1$ with a
contractive linear right inverse. The space $\Lip(M)$ is not
Grothendieck, fails the approximation property, and has every
separable Banach space as a quotient.
\end{corollary}

\begin{proof}
Taking $Z=c_0$ in Lemma~\ref{lem:dual} gives contractions $T,J$ with
$TJ=I_{\ell_1}$. The sequence $u_n=\mathbf{1}_{\{j\ge n\}}$ in $\ell_\infty$ is weak$^*$-null but not weakly null. If $\Lip(M)$ were Grothendieck, $T^*u_n$ would be weakly null, and
so would $J^*T^*u_n=u_n$. 
Since every separable Banach space $Y$ is a quotient of $\ell_1$, there exists a bounded linear surjection $Q:\ell_1\to Y$. Hence $QT:\Lip(M)\to Y$ is a bounded linear surjection.

Finally take a separable reflexive space $E$ without the approximation
property as in Enflo \cite{Enflo}. Its dual is separable, so taking
$Z=E^*$ gives contractions $U:E\to\Lip(M)$ and $V:\Lip(M)\to E$
with $VU=I_E$. If finite-rank operators $A$ approximate the identity
on the image $U(K)$ of a compact set $K\subset E$, then $VAU$ does
so on $K$ with at most the same error. This contradicts the choice of $E$.
\end{proof}

For $M=X$ this answers \cite[Problem~6.4]{BKS}.

\section*{Acknowledgments}
The original draft of this manuscript was generated entirely by
GPT-Astra 6.2 in response to my request to solve the problem and a
series of follow-up prompts. I have since substantially revised the
exposition and expanded the proofs with further AI assistance.
The simplified scalar construction in Section~\ref{sec:scalar}
was also developed with AI assistance. I have personally verified
the mathematical arguments and take full responsibility for the
contents of this manuscript.

\end{document}